\documentclass[10pt,reqno]{amsart}

\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{url}
\usepackage[margin=1in]{geometry}

\theoremstyle{plain}
\newtheorem*{theorem}{Theorem A}
\newtheorem*{propB}{Proposition B}
\newtheorem*{saouterlemma1}{Lemma 1 \normalfont(Saouter \cite{Saouter1998}, page 864; from Theorem 5 of Brillhart, Lehmer, and Selfridge \cite{BLS1975})}
\newtheorem*{saouterthm1}{Theorem 1 \normalfont(Saouter \cite{Saouter1998}, page 864)}
\newtheorem*{saouterlemma2}{Lemma 2 \normalfont(Saouter \cite{Saouter1998}, page 864)}
\newtheorem*{saouterthm2}{Theorem 2 \normalfont(Saouter \cite{Saouter1998}, page 864)}

\title[A prime ladder for odd Goldbach up to $10^{20}$]{Saouter's primality criterion and a ladder of 25 Proth primes for the odd Goldbach conjecture up to $10^{20}$}
\author{Steve Hubbard}
\address{Independent Researcher}

\begin{document}

\begin{abstract}
In 1998 Saouter checked the odd Goldbach conjecture up to $10^{20}$ by means of a ladder of primes. We give proofs of the primality criterion used there and observe that the constant $1258213$ in the formula for the ladder primes on page 865 of that paper should be read as $12582913 = 3\cdot 2^{22}+1$; this form of the formula also appears in a 2022 book by Heidenreich, and the misprint affects neither the method of Saouter nor his table; we do not recompute his full ladder. We also record that, taking as a hypothesis the computation of Oliveira e Silva, Herzog, and Pardi that every even integer from $4$ to $4\cdot 10^{18}$ is a sum of two primes, a ladder made of the prime $3$ and only $25$ Proth primes shows that every odd integer from $7$ to $10^{20}$ is a sum of three primes. The range itself is not new; larger ranges have been known since 2003.
\end{abstract}

\maketitle

\section{Introduction}

A ladder of primes, that is, an increasing sequence of odd primes in which consecutive terms differ by less than the bound of an even Goldbach computation, transfers that computation to the ternary problem: if $n$ is odd, $p$ is a prime, and $n-p$ is a sum of two primes, then $n = p + (n-p)$ is a sum of three primes. Saouter \cite{Saouter1998} used this to check the odd Goldbach conjecture up to $10^{20}$, with the even Goldbach computation up to $4\cdot 10^{11}$ of Sinisalo \cite{Sinisalo1993} and a ladder of about $250\cdot 10^6$ primes. Larger ranges followed. Ramar\'e and Saouter \cite[Corollary~1]{RamareSaouter2003} showed, by means of short intervals containing primes, that every odd integer $n$ with $1<n\le 1.13256\cdot 10^{22}$ is a sum of at most three primes. Helfgott and Platt \cite{HelfgottPlatt2013} verified the ternary conjecture up to $8.875\cdot 10^{30}$ by a ladder made mainly of Proth primes, and Helfgott \cite{Helfgott2013}, using that computation for the smaller integers, has proved it for all odd integers from $7$ on. The binary Goldbach conjecture remains open, and nothing here bears on it.

With the even Goldbach computation of Oliveira e Silva, Herzog, and Pardi \cite{OSP2014} as input, the ladder to $10^{20}$ becomes short enough to print in full.

\begin{theorem}
Assume that every even integer from $4$ to $4\cdot 10^{18}$ is a sum of two primes, as computed in \cite{OSP2014}. Then every odd integer from $7$ to $10^{20}$ is a sum of three primes, by a ladder consisting of $3$ and the $25$ Proth primes of Table~\ref{tab:proth-rungs}.
\end{theorem}

Larger ranges are known even from the same even Goldbach input: the abstract of \cite{OSP2014} derives the odd conjecture up to $8.37\cdot 10^{26}$ from it and a result of Ramar\'e and Saouter, and Kadiri and Lumley \cite[Corollary~1.2]{KadiriLumley2014} reach about $7.864\cdot 10^{27}$. The range of \cite{HelfgottPlatt2013} is larger still. The saving from about $250\cdot 10^6$ rungs to $25$ comes entirely from the larger even Goldbach input. The ladder structure is Saouter's and the use of Proth primes follows \cite{HelfgottPlatt2013}; we claim no new range or method. The interest of the list is that each of its primes can be checked by a single modular exponentiation.

The second purpose is a remark for readers of \cite{Saouter1998}. The formula for the ladder primes printed on page 865 does not produce the primes of the accompanying table with the constant shown there, but does so once a single digit is inserted (Proposition B). The corrected form of the formula is already in print: Heidenreich \cite[p.~62]{Heidenreich2022}, in a popular account, quotes Saouter's ladder formula with the constant $12582913$. We claim no priority for that value; we record the comparison with the printed page and the proof that the constant $12582913$ is consistent with the construction, the table, and the two end primes.

Section 2 treats Saouter's primality criterion, Section 3 the constant and the table, and Section 4 proves Theorem A. Saouter's full ladder is not recomputed.

\section{Saouter's primality criterion}

In \cite{Saouter1998} one exhibits primes $p_0<p_1<\dots<p_P$ with $p_0<4\cdot 10^{11}$, with $p_{i+1}-p_i<4\cdot 10^{11}$, and with $p_P>10^{20}$; at least about $250\cdot 10^6$ primes are needed. To prove a number $N$ of this size prime without factoring $N-1$ in full, Saouter uses a special case of the criteria of Brillhart, Lehmer, and Selfridge \cite{BLS1975}. The same lemma, with the factorization argument, appears as Lemma 8 of Ramar\'e and Saouter \cite{RamareSaouter2003}. We include the proofs for the convenience of the reader.

\begin{saouterlemma1}
Let $N = RF + 1$ be odd with $R,F$ positive integers, $F$ even, the factorization of $F$ known, and $\gcd(R, F) = 1$. Suppose an integer $a$ satisfies
\[
a^{N-1} \equiv 1 \pmod{N}
\quad\text{and}\quad
\gcd\bigl(a^{(N-1)/p} - 1,\, N\bigr) = 1
\]
for every prime $p$ dividing $F$. Write $R = 2Fs + r$ with $0 \le r < 2F$. If $N < 2F^3$, then $N$ is prime if and only if $s = 0$ or $r^2 - 8s$ is not a perfect square.
\end{saouterlemma1}

\begin{proof}
Let $q$ be a prime divisor of $N$, let $d$ be the order of $a$ modulo $q$, and let $p^e$ be the exact power of a prime $p$ in $F$. Then $d$ divides $N-1$, since $a^{N-1}\equiv 1 \pmod q$, but $d$ does not divide $(N-1)/p$, since $q$ does not divide $a^{(N-1)/p}-1$. Hence the power of $p$ in $d$ equals the power of $p$ in $N-1$, which is at least $e$. Therefore $F$ divides $d$, and $d$ divides $q-1$ by Fermat's theorem, so $q \equiv 1 \pmod F$. Consequently every positive divisor of $N$, being a product of such primes, is congruent to $1$ modulo $F$. Also, $R$ is odd because $F$ is even and $\gcd(R,F)=1$, and hence $r = R - 2Fs$ is odd.

Suppose first that $N$ is composite. Then $N=(uF+1)(vF+1)$ with integers $u,v\ge 1$, so that
\[
R = uvF + u + v.
\]
Since $uvF^2 < N < 2F^3$, we have $uv<2F$. From $(u-1)(v-1)\ge 0$ we get $u+v\le uv+1\le 2F$. Since $uvF$ is even and $R$ is odd, $u+v$ is odd, so $u+v<2F$, and one of $u,v$ is even, so $uv$ is even. Thus $R = 2F(uv/2) + (u+v)$ with $0<u+v<2F$, and uniqueness of division by $2F$ gives $s = uv/2 \ge 1$ and $r=u+v$. Hence $r^2-8s=(u-v)^2$ is a perfect square.

Conversely, suppose that $s\ge 1$ and $r^2-8s=t^2$ with $t\ge 0$. Since $r$ is odd, $t$ is odd, so $u=(r+t)/2$ and $v=(r-t)/2$ are integers with $u+v=r>0$ and $uv=2s>0$. Hence $u,v\ge 1$, and
\[
(uF+1)(vF+1) = 2sF^2 + rF + 1 = RF+1 = N,
\]
so $N$ is composite.
\end{proof}

When $F$ is a power of $2$ the hypotheses reduce to a single modular exponentiation.

\begin{saouterthm1}
Let $N = 2^{22}R + 1$ with $N < 10^{20}$ and $R$ odd, and suppose there is some integer $a$ with
\[
a^{(N-1)/2} \equiv -1 \pmod{N}.
\]
Write $R = 2\cdot 2^{22}s + r$ with $0 \le r < 2\cdot 2^{22}$. Then $N$ is prime if and only if $s = 0$ or $r^2 - 8s$ is not a perfect square.
\end{saouterthm1}

\begin{proof}
Take $F=2^{22}$ in Lemma 1. The only prime dividing $F$ is $2$, and $\gcd(R,F)=1$. Squaring the congruence gives $a^{N-1}\equiv 1 \pmod N$, and $a^{(N-1)/2}-1\equiv -2 \pmod N$ is prime to the odd number $N$. Finally $2F^3 = 2^{67} > 10^{20}$.
\end{proof}

The same argument applies, with no other change, to every $N<2^{67}$ of this shape; we use this in Section 3. Saouter then fixes the base $a=5$ by restricting the residue of $N$ modulo $10$.

\begin{saouterlemma2}
A prime $N\equiv 3\pmod{10}$ satisfies $5^{(N-1)/2} \equiv -1 \pmod{N}$.
\end{saouterlemma2}

\begin{proof}
Since $5\equiv 1 \pmod 4$ and $N\equiv 3 \pmod 5$, Euler's criterion and quadratic reciprocity give
\[
5^{(N-1)/2}\equiv\Bigl(\frac{5}{N}\Bigr)=\Bigl(\frac{N}{5}\Bigr)=\Bigl(\frac{3}{5}\Bigr)=-1 \pmod N. \qedhere
\]
\end{proof}

\begin{saouterthm2}
Let $N = 2^{22}R + 1$ with $N < 10^{20}$, $N \equiv 3 \pmod{10}$ and $R$ odd, and suppose $5^{(N-1)/2} \equiv -1 \pmod{N}$. Write $R = 2\cdot 2^{22}s + r$ with $0 \le r < 2\cdot 2^{22}$. Then $N$ is prime if and only if $s = 0$ or $r^2 - 8s$ is not a perfect square.
\end{saouterthm2}

This is Theorem 1 with $a=5$. By Lemma 2, the requirement on $5$ rejects no prime of the class considered.

\section{The formula for the ladder primes}

The algorithm on page 864 of \cite{Saouter1998} starts at $p_0 = 138412033 = 33\cdot 2^{22}+1$, the least prime $N=2^{22}R+1$ with $R$ odd and $N\equiv 3 \pmod{10}$. From each ladder prime $p$ it takes the candidate $p+95360\cdot 2^{22}$, where $95360\cdot 2^{22}$ is the largest multiple of $10\cdot 2^{22}$ below $4\cdot 10^{11}$, and lowers the candidate by $10\cdot 2^{22}$ as long as it is composite; the first prime reached is the next ladder prime. Page 865 reports the last prime of the ladder as $100000000209366024193$ and lists in its own Table~1, called Saouter's Table~1 below, the first $100$ values of a parameter $k$, with the ladder primes given as
\[
N'(k) = 5\cdot 2^{23}\cdot k + 1258213.
\]
Put
\[
N(k) = 5\cdot 2^{23}\cdot k + 12582913 .
\]

\begin{propB}
\begin{enumerate}
\item[\textup{(1)}] $N(k) = 2^{22}(10k+3)+1$, so $N(k)\equiv 3 \pmod{10}$ and the cofactor $10k+3$ is odd.
\item[\textup{(2)}] $N(3) = 138412033$ and $N(2384185796007) = 100000000209366024193$, the first and last primes reported in \cite{Saouter1998}.
\item[\textup{(3)}] $N'(3) = 127087333 = 19\cdot 6688807$ is composite, $N'(k)$ is never congruent to $1$ modulo $2^{22}$, and $N(k)-N'(k) = 11324700$.
\item[\textup{(4)}] All $100$ values of $k$ in Saouter's Table~1 give primes $N(k)$, strictly increasing with consecutive differences below $4\cdot 10^{11}$.
\end{enumerate}
\end{propB}

\begin{proof}
Since $12582913 = 3\cdot 2^{22}+1$ and $5\cdot 2^{23} = 10\cdot 2^{22}$, we get (1); note that $2^{22}\equiv 4 \pmod{10}$, so $N(k)\equiv 4\cdot 3+1\equiv 3$. Part (2) is substitution: $10k+3$ equals $33$ and $23841857960073$ respectively. For (3), $N(k)-N'(k) = 12582913-1258213 = 11324700$, and $N'(k)\equiv 1258213 \pmod{2^{22}}$ with $1<1258213<2^{22}$. For (4) one applies Theorem 2 to each of the $100$ numbers: a direct computation shows that $5^{(N-1)/2}\equiv -1 \pmod N$ and that $s=0$ or $r^2-8s$ is not a square. Here $s=1$ for $11$ of the values and $s=0$ for the other $89$. The differences are computed directly; the largest is $399968829440 = 95360\cdot 2^{22}$.
\end{proof}

Conversely to part (1), every $N=2^{22}R+1$ with $R\ge 1$ odd and $N\equiv 3\pmod{10}$ equals $N(k)$ for some integer $k\ge 0$. Indeed $2^{22}\equiv 4\pmod{10}$ gives $4R\equiv 2\pmod{10}$, so $2R\equiv 1$ and $R\equiv 3\pmod 5$; as $R$ is odd, $R\equiv 3\pmod{10}$, that is, $R=10k+3$. Since $N(k)$ increases with $k$, the numbers of this shape below $N(3)$ are exactly $N(0)$, $N(1)$ and $N(2)$, and
\begin{align*}
N(0) &= 12582913 = 7\cdot 313\cdot 5743,\\
N(1) &= 54525953 = 17\cdot 19\cdot 223\cdot 757,\\
N(2) &= 96468993 = 3^2\cdot 29\cdot 31\cdot 11923
\end{align*}
are composite. Hence $p_0=N(3)$ is the least prime of its shape. The constant $12582913$ is the value $N(0)$ and is not itself a ladder prime. By direct computation, $9$ of the $100$ numbers $N'(k)$ are prime, and running the algorithm of page 864 from $p_0$ reproduces the $100$ entries of Saouter's Table~1 exactly; they begin $3, 9537, 19059, 28575$ and end with $942973$. The misprint therefore affects neither the method of \cite{Saouter1998}, nor the entries of its table, nor its two end primes. As the full ladder is not recomputed here, we make no new check of the conclusion of that paper.

The last prime $N=100000000209366024193$ exceeds $10^{20}$, as a ladder crossing $10^{20}$ must, and so lies just outside the range stated in Theorem 2. It is below $2^{67}\approx 1.48\cdot 10^{20}$, so the criterion still applies, by the remark after Theorem 1. Here $R=23841857960073$, $s=2842170$, $r=7960713$, and
\[
r^2-8s = 63372928731009
\]
is not a square, since it lies strictly between $7960711^2$ and $7960712^2$; moreover $5^{(N-1)/2}\equiv -1 \pmod N$.

\section{A ladder of 25 Proth primes}

\begin{proof}[Proof of Theorem A]
We first establish the primes. Let $N = k\cdot 2^{34}+1$ with $0<k<2^{34}$, and suppose $a^{(N-1)/2}\equiv -1 \pmod N$. This is Proth's criterion, and $N$ is prime: any prime $q$ dividing $N$ is odd, so $a^{(N-1)/2}\equiv -1\not\equiv 1\pmod q$, and the order of $a$ modulo $q$ divides $N-1$ but not $(N-1)/2$, so it is divisible by $2^{34}$, whence $q>2^{34}$; since $N<2^{68}$, we have $q>\sqrt{N}$, and $N$ has no prime factor at most $\sqrt N$. Table~\ref{tab:proth-rungs} lists $25$ values of $k$ with a base $a$ satisfying the congruence, checked by modular exponentiation. The first and last primes are
\[
3999998442578378753 = 232830553\cdot 2^{34}+1
\]
and
\[
99999983948045221889 = 5820765157\cdot 2^{34}+1.
\]

\begin{table}[htbp]
\centering
\small
\caption{The 25 Proth prime rungs $N = k\cdot 2^{34} + 1$ and witness bases $a$ in the proof of Theorem A.}
\label{tab:proth-rungs}
\begin{tabular}{@{}rr@{\hspace{2.5em}}rr@{}}
\toprule
$k$ & $a$ & $k$ & $a$ \\
\midrule
$232830553$  & $3$  & $3259628295$ & $13$ \\
$465661177$  & $3$  & $3492458899$ & $3$  \\
$698491779$  & $5$  & $3725289523$ & $3$  \\
$931322415$  & $7$  & $3958120159$ & $3$  \\
$1164153045$ & $7$  & $4190950765$ & $3$  \\
$1396983685$ & $3$  & $4423781383$ & $3$  \\
$1629814317$ & $11$ & $4656612025$ & $3$  \\
$1862644839$ & $5$  & $4889442663$ & $5$  \\
$2095475355$ & $7$  & $5122273297$ & $3$  \\
$2328305925$ & $7$  & $5355103933$ & $3$  \\
$2561136565$ & $3$  & $5587934515$ & $3$  \\
$2793967113$ & $5$  & $5820765157$ & $3$  \\
$3026797689$ & $5$  &              &      \\
\bottomrule
\end{tabular}
\end{table}

Let $B = 4\cdot 10^{18}$, and consider the ladder consisting of $3$ followed by the $25$ primes in increasing order. It is strictly increasing, and every difference between consecutive terms is at most $B-2$, the largest being $3999999971586736128$. If $p$ is an odd prime, $n$ is odd, and $p+4\le n\le p+B$, then $n-p$ is even with $4\le n-p\le B$, so by hypothesis $n-p$ is a sum of two primes and $n$ is a sum of three. Say that $p$ covers these $n$. For consecutive terms $p<p'$ of the ladder we have $p'+4\le p+B+2$, and $p+B+2$ is the least odd integer above $p+B$, so the odd integers covered by $p$ and by $p'$ form one unbroken run. Starting at $p=3$, which covers the odd $n$ from $7$ to $B+3$, induction along the ladder covers every odd integer from $7$ up to the last prime plus $B$, which is
\[
103999983948045221889 \ge 10^{20}. \qedhere
\]
\end{proof}

\section{Verification}

The main results are checked in Lean 4 with Mathlib (toolchain \texttt{v4.35.0-rc3}): Lemma 1 for every even $F$, Saouter's Theorems 1 and 2 and Lemma 2, the primality of the $100$ numbers from Saouter's Table~1 and of the two end primes, the identities for $N(k)$ and $N'(k)$, and Theorem A. In Theorem A the even Goldbach computation of \cite{OSP2014}, printed there (abstract, page 2033) as ``confirmed to be true for all even numbers not larger than $4\cdot 10^{18}$'', is an explicit hypothesis, not proved and not an axiom. The counts $9$, $11$ and $89$, the largest difference in Saouter's Table~1, the three factorizations of $N(0),N(1),N(2)$ and the leastness of $p_0$, the rerun of the algorithm, and the comparison with \cite{Heidenreich2022} are outside the Lean development.

\smallskip
\begin{sloppypar}
\noindent\emph{Code availability.} The folder \texttt{entries/saouter1998} of
\url{https://github.com/sthubbar/goldbach-lean}, at commit \texttt{39d1ce6db8\allowbreak b634233ed2\allowbreak 9c2aa3e3dc\allowbreak f1218400dc}, Apache-2.0; run \texttt{lake build} in that folder. The statements are collected in \texttt{ChallengeSaouter1998.lean}; Theorem A there is \texttt{ProthLadder.\allowbreak ternaryGoldbachUpTo\_\allowbreak 1e20\_\allowbreak of\_\allowbreak even}. The proofs use only the axioms \texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}, and no \texttt{native\_decide}. The result is listed, which is not peer review, in the Palomar Registry as \texttt{PALOMAR-2026-11-02-000012}, version 1.
\end{sloppypar}

\medskip
Steve Hubbard designed the research program and directed this work. AI tools, Claude, Codex, Gemini and Antigravity, were used to write the Lean code and draft the text. No human expert has reviewed the mathematics. The author takes full responsibility for the content.

\end{document}